\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfencoding=auto]{hyperref}

\title[A finite-color partition relation for \texorpdfstring{$\omega_1^2$}{omega-one squared}]
      {A finite-color partition relation for \texorpdfstring{$\omega_1^2$}{omega-one squared}}
\author{Will Howe}
\email{\href{mailto:howew@purdue.edu}{\textcolor{black}{howew@purdue.edu}}}
\author{Grant Huffman}
\email{\href{mailto:huffma97@purdue.edu}{\textcolor{black}{huffma97@purdue.edu}}}
\author{Jensen Kohlmeyer}
\email{\href{mailto:jenwin@purdue.edu}{\textcolor{black}{jenwin@purdue.edu}}}
\author{Liam Kruer}
\email{\href{mailto:kruerl@purdue.edu}{\textcolor{black}{kruerl@purdue.edu}}}
\date{November 11, 2026}
\thanks{The authors acknowledge the assistance of OpenAI's Codex and AI research agents in developing and checking the argument and preparing the manuscript.}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\row}{row}
\newcommand{\stock}{$B$-stock}

\allowdisplaybreaks[1]
\hypersetup{
  pdftitle={A finite-color partition relation for omega-one squared},
  pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, Liam Kruer},
  pdfsubject={A ZFC proof of Erdos problem 1171}
}

\begin{document}

\begin{abstract}
We prove in ZFC that
\[
  \omega_1^2 \longrightarrow
  \bigl(\omega_1\cdot\omega,\underbracket[.45pt][1.7pt]{3,\ldots,3}_{k}\bigr)^2_{k+1}
  \qquad (k<\omega),
\]
answering Erd\H{o}s problem~1171. Under a Baire category hypothesis,
a branch through a countable tree of reservoirs enables an induction on the
positive colors. We then show that Cohen forcing supplies the category
hypothesis and that a homogeneous set of order type \(\omega_1\cdot\omega\)
in a ground-model coloring reflects to the ground model.
\end{abstract}

\maketitle

\section{Introduction}

The binary case of the partition relation below is due to Erd\H{o}s and
Hajnal~\cite{EH71}, and the case of two positive colors is due to Baumgartner
and Hajnal~\cite{BH87}. Under \(\mathrm{MA}(\aleph_1)\), Baumgartner
proved \(\omega_1\cdot\omega\to(\omega_1\cdot\omega,3)^2\)~\cite{B89}.
Applying that relation to each positive color in turn gives the
finite-color conclusion under the same hypothesis. The question for
arbitrary finite palettes in ZFC appears as problem~7.84 in the
1999 booklet \emph{Some of Paul's Favorite Problems}~\cite{Va99} and as
problem~1171 in Bloom's catalogue~\cite{E1171}. See Komj\'ath
\cite[pp.~442--443]{Komjath} for a discussion of the small palettes.

\begin{theorem}\label{thm:main}
For every \(k<\omega\), every coloring
\(c:[\omega_1^2]^2\to\{0,1,\ldots,k\}\) has a color-\(0\) homogeneous set of
inherited order type \(\omega_1\cdot\omega\), or a monochromatic triangle in
one of the colors \(1,\ldots,k\).
\end{theorem}

The proof first reduces to colorings whose positive edges satisfy a
condition on the row and column coordinates. A category argument then
produces a color-\(0\) set in these colorings. The final step transfers this
conclusion from a Cohen extension to the ground model.

\section{Rows and the reduction to nested edges}\label{sec:rows}

Put \(\Omega=\omega_1^2\) and \(B=\omega_1\cdot\omega\). Write
\((a,\alpha)\) for the point \(\omega_1 a+\alpha\), where
\(a,\alpha<\omega_1\). The row of this point is \(a\), and its column is
\(\alpha\). Thus the ordinal order on \(\Omega\) is lexicographic, with
the row compared first. A \emph{thick slice} is an uncountable subset
of one row. A \emph{\stock} is a union of thick slices in a strictly
increasing sequence of rows of length \(\omega\). For distinct points
\(x,y\), write \(c(x,y)=c(\{x,y\})\).

A set contains an inherited copy of \(B\) if and only if it has infinitely
many thick rows. In that case its first \(\omega\) thick rows give a
\stock, since every thick slice has order type \(\omega_1\). For the
converse, suppose it has exactly \(m<\omega\) thick rows. All rows before
or between those thick rows contribute countable order types, which are
absorbed by the following thick slice. The remaining tail is an
\(\omega_1\)-sum of countable order types, of order type at most
\(\omega_1\). Thus the set has order type at most \(\omega_1(m+1)<B\).
In particular, a color-\(0\) copy of \(B\) exists precisely when there is
a color-\(0\) \stock.

Call a set \emph{full} if it has uncountably many thick rows and
\emph{small} otherwise. Small sets form a \(\sigma\)-ideal. Indeed, in a
countable union of small sets, any row outside the countable union of
their thick-row sets still has a countable slice. A tail of a full set
above any fixed row is full.

\begin{lemma}[Thinning]\label{lem:thinning}
Let \(\mathcal U\) be a family of thick slices in distinct rows. Specify
forbidden unordered edges between different slices. If each point has
at most countably many forbidden neighbors in every other slice, then
each slice has a thick subslice and the union of the subslices contains
no forbidden edge.
\end{lemma}

\begin{proof}
There are at most \(\aleph_1\) slices. Schedule \(\aleph_1\) choices
from each slice in a recursion of length \(\omega_1\). At a given stage
there are only countably many previous choices. In the current slice,
avoid the points already chosen and the forbidden neighbors of all
points chosen in other slices. This excludes only countably many
points. Each slice receives \(\aleph_1\) distinct choices, and any
forbidden edge would have been excluded when its second endpoint was
chosen.
\end{proof}

\begin{lemma}\label{lem:onesided}
Let \(G\) be a triangle-free graph on a \stock. Suppose each vertex has
at most countably many neighbors in any fixed earlier row of the stock.
Then \(G\) has an independent \stock.
\end{lemma}

\begin{proof}
Suppose there is no independent \stock. The neighborhood of a vertex
is independent, so it is thick in only finitely many rows. For each
row of the stock, pass to a thick slice on which the finite set of
later rows with thick neighborhoods is constant. This is possible
because the countable row set has only countably many finite subsets.

Choose an increasing infinite subsequence of the rows by avoiding,
at each step, the finitely many later rows marked by the previously
chosen rows. Between any two chosen slices the degrees in both
directions are now countable. Within each slice we can also find a
thick independent set. If a vertex has an uncountable neighborhood in
the slice, that neighborhood is independent. Otherwise an
\(\omega_1\)-recursion gives an independent set, since at each stage
only countably many vertices are excluded by the earlier choices.
After making each slice independent, apply Lemma~\ref{lem:thinning}
to the cross edges. This gives an independent \stock, a contradiction.
\end{proof}

A coloring is \emph{nested} if every positive edge from
\((a,\alpha)\) to \((b,\beta)\) with \(a\le b\) satisfies
\[
  a<b<\beta<\alpha .
\]
In a nested coloring each row is color-\(0\) homogeneous, and each
point has at most countably many positive neighbors in any fixed later
row.

\begin{lemma}\label{lem:nested}
If there is a counterexample to Theorem~\ref{thm:main} for a given
\(k\), there is a nested counterexample for that same \(k\).
\end{lemma}

\begin{proof}
Given a counterexample \(c\), recolor every nonnested edge with color
\(0\). The new coloring cannot acquire a positive monochromatic
triangle. Suppose it has a color-\(0\) \stock. In each slice, discard
the points whose column is at most their row, leaving a thick slice.
For retained points \((a,\alpha),(b,\beta)\) with \(a<b\), an originally
positive edge must satisfy \(\alpha\le\beta\). Otherwise
\(a<b<\beta<\alpha\), so the edge would have remained positive. For a
fixed later point, its original positive neighbors in any fixed earlier
row thus lie in a countable set of columns.

Apply Lemma~\ref{lem:onesided} successively to the graphs of colors
\(1,\ldots,k\) of the original coloring, retaining a \stock{} at each
step. The graphs are triangle-free and the backward degree bound
persists under restriction. The final stock is color-\(0\) homogeneous
for \(c\), contradicting the choice of \(c\).
\end{proof}

\section{Full sets and backward incidence}\label{sec:incidence}

Fix a nested coloring \(c\) with positive palette \(K=\{1,\ldots,k\}\).
Suppose it has neither a positive monochromatic triangle nor a
color-\(0\) \stock. The case \(k=0\) is immediate, so we may take
\(k\ge1\).

\begin{lemma}\label{lem:incidence}
There is a full set \(X\subseteq\Omega\) such that, for every thick slice
\(U\subseteq X\) and every full \(Z\subseteq X\) entirely above the row
of \(U\), there is a positive edge joining \(U\) to \(Z\). For such an
\(X\) and any thick slice \(U\subseteq X\), the set of later \(y\in X\)
for which
\[
  \{x\in U:c(x,y)\in K\}
\]
is countable is small.
\end{lemma}

\begin{proof}
If no full set has the first property, start with \(\Omega\). Choose a
thick slice and a full later subset with no positive cross edge between
them, then repeat inside that later set. The chosen slices lie in
strictly increasing rows and have only color-\(0\) edges between them.
Each slice also has only color-\(0\) edges within its row, by nesting.
This gives a color-\(0\) \stock.

Fix \(X\) with the first property. If the exceptional set in the second
assertion is full, choose one thick slice in each of its thick rows.
Use Lemma~\ref{lem:thinning} on these slices and \(U\), with the positive
edges incident to \(U\) as the forbidden edges. The backward degrees
into \(U\) are countable by the definition of the exceptional set, and
the forward degrees into each later slice are countable by nesting.
The thinned slice of \(U\) and the full union of the other thinned
slices contradict the first property.
\end{proof}

Since small sets form a \(\sigma\)-ideal, for any countable family of
thick slices of \(X\) one can exclude one small set and require every
remaining point above the slices to have uncountably many positive
neighbors in each of them.

\section{The category argument}\label{sec:category}

The category hypothesis is that every family of at most \(\aleph_1\)
dense open subsets of \(\omega^\omega\) has nonempty intersection.

\begin{proposition}\label{prop:category}
Assume the category hypothesis. Then the conclusion of Theorem~\ref{thm:main} holds.
\end{proposition}

\begin{proof}
Suppose there is a counterexample. Apply Lemma~\ref{lem:nested} and
choose \(X\) as in Lemma~\ref{lem:incidence}. We introduce the data
used in the induction.

For a \stock{} \(A\subseteq X\), write \(R(A)\) for its row set and
\(A_a\) for its slice in row \(a\). If \(y\in X\) is above all its rows
and \(\ell\in K\), put
\[
 M_\ell(A,y)=\{a\in R(A):|\{x\in A_a:c(x,y)=\ell\}|=\aleph_1\}.
\]
We say that the \(\ell\)-fiber at \(y\) is \emph{thick} on row \(a\)
if \(a\in M_\ell(A,y)\), and \emph{thin} otherwise. With \(A\) we
use a proper ideal \(J\) on \(R(A)\) containing all finite sets,
a set \(L\subseteq K\), and a cutoff \(\gamma<\omega_1\) bounding the
rows of \(A\). We require
\begin{equation}\label{eq:marks}
 M_\ell(A,y)\in J
 \qquad
 \text{for all \(\ell\in L\) and \(y\in X\) with \(\row(y)>\gamma\).}
\end{equation}
A row set outside \(J\) is \(J\)-positive. On a substock whose row
set \(S\) is \(J\)-positive, the restriction
\(J\!\upharpoonright S=\{E\subseteq S:E\in J\}\) is proper.
Restriction to such a substock preserves \eqref{eq:marks}, since
thinning cannot enlarge any mark set on the retained rows.

Data satisfying \eqref{eq:marks} cannot have \(L=K\). To see this,
take a point \(y\in X\) above \(\gamma\) and outside the countable
union of the exceptions from Lemma~\ref{lem:incidence} for the slices
of \(A\). Every slice contains uncountably many positive neighbors
of \(y\), so in every row some positive color has a thick fiber.
Thus \(R(A)=\bigcup_{\ell\in K}M_\ell(A,y)\in J\), contradicting
properness.

We prove by induction on \(r\le k\) that every full \(Y\subseteq X\)
contains a \stock{} with data satisfying \eqref{eq:marks} and
\(|L|\ge r\). For \(r=0\), choose any \stock{} in \(Y\), take
\(J\) to be the ideal of finite sets, and let \(L=\varnothing\).
We give the induction step in three parts.

\medskip
\noindent\textit{A countable tree of reservoirs.}
Assume the assertion for \(r\) and fix a full \(Y\subseteq X\).
The root reservoir is \(Y\). At each node \(s\) choose, in its
full reservoir \(Y_s\), a stock \(A_s\) and data \(J_s,L_s,\gamma_s\)
given by the induction hypothesis. For each \(a\in R(A_s)\) set
\begin{equation}\label{eq:child}
 C_{s,a}=\bigl\{y\in Y_s:\row(y)>\gamma_s,\ 
             a\notin M_\ell(A_s,y)\ \text{for all }\ell\in L_s\bigr\}.
\end{equation}
If \(C_{s,a}\) is full, include a child indexed by \(a\) with that
reservoir. The row index distinguishes children even when their
reservoirs coincide. Each level is countable and there are only
countably many levels. Along a branch, every stock lies above
the preceding stock's cutoff.

Choose \(\gamma_*<\omega_1\) bounding all the \(\gamma_s\). From
the full tail of \(Y\) above \(\gamma_*\), exclude all nonfull
classes \(C_{s,a}\) and all the exceptional sets in
Lemma~\ref{lem:incidence} for the slices of all \(A_s\).
These are countably many small sets. Fix a point \(h\) that remains.

At a node \(s\) with \(h\in Y_s\), the rows on which every color
in \(L_s\) is thin at \(h\) form a \(J_s\)-positive set. Its
complement is a finite union of sets in \(J_s\). On each of these
rows, some color in \(K\setminus L_s\) is thick at \(h\), because
\(h\) has uncountably many positive neighbors in each slice and
\(K\) is finite. Since \(J_s\) is closed under finite unions, there
is some \(i_s\in K\setminus L_s\) for which the set \(D_s\) of rows
having both properties is \(J_s\)-positive.
For every \(a\in D_s\) we have \(h\in C_{s,a}\), and \(C_{s,a}\)
is full by the choice of \(h\). Starting at the root, keep just
these children. The resulting tree branches countably infinitely
at every node, since the finite sets belong to \(J_s\). Enumerating
the children at each node identifies its branch space, with the
cylinder topology, with \(\omega^\omega\).

\medskip
\noindent\textit{A branch meeting all finite requirements.}
A node \(s\) has type \((L_s,i_s)\). For any finite set \(F\subseteq X\)
of points above \(\gamma_*\), at each node \(s\) one can choose a row
in \(D_s\) on which all fibers at points of \(F\) in colors in \(L_s\)
are thin. Indeed, the union of the mark sets
\(M_\ell(A_s,y)\) for \(y\in F\), \(\ell\in L_s\), belongs to \(J_s\)
by \eqref{eq:marks}, whereas \(D_s\) is \(J_s\)-positive.

For each such \(F\), each type \(\tau\), and each \(n<\omega\), impose
the following requirement on a branch. At a node of type \(\tau\)
of depth at least \(n\), it chooses a row with all these fibers thin,
or it has a prefix with no extension node of type \(\tau\) at depth
at least \(n\). Here an extension may be the prefix itself. Both
alternatives are witnessed by finite prefixes, so the requirement is
open. It is dense because from any given prefix we can extend to a
node of the specified type and depth and make the required choice,
if such a node exists. If none exists, the prefix already witnesses
the second alternative.

There are at most \(\aleph_1\) requirements because \(X\) has
cardinality \(\aleph_1\) and there are finitely many types. The category
hypothesis gives a branch meeting all of them. For any type
occurring infinitely often along this branch, the second alternative
is impossible. Hence for every finite \(F\) as above, the branch makes
the simultaneous thin choice at arbitrarily late occurrences of that
type.

\medskip
\noindent\textit{Increasing the set of marked colors.}
Choose a type \((L,i)\) that occurs infinitely often on this branch.
At each occurrence take, in its chosen row, the thick \(i\)-fiber
at \(h\). These slices form a \stock{} in \(Y\). Its vertices are
all \(i\)-neighbors of \(h\), so it contains no \(i\)-edge.

For a retained slice chosen at node \(s\) in row \(a\), every vertex
of a later retained slice lies in \(C_{s,a}\). Thus \eqref{eq:child}
gives countable backward degrees into the earlier slice for every
color in \(L\). Nesting gives countable forward degrees into each
later slice. Apply Lemma~\ref{lem:thinning} to remove all cross edges
in colors from \(L\). Denote the resulting \stock{} by \(A\). Its
positive internal colors lie in \(K\setminus(L\cup\{i\})\).

For every finite \(F\subseteq X\) above \(\gamma_*\), there are
infinitely many rows of \(A\) outside all \(M_\ell(A,y)\) with
\(y\in F\) and \(\ell\in L\). These are rows at which the branch
made the simultaneous thin choice, a property preserved by taking
subsets of the slices. Let \(J\) be the ideal on \(R(A)\) generated
by the finite sets and all \(M_\ell(A,y)\) for \(\ell\in L\) and
\(\row(y)>\gamma_*\). Every finite union of generators has infinite
complement, so \(J\) is proper.

Among the substocks of \(A\) on \(J\)-positive row sets choose one,
\(A'\), with the fewest positive internal colors. Write \(P\)
for its positive palette and \(J'=J\!\upharpoonright R(A')\).
Any substock of \(A'\) on a \(J'\)-positive row set uses every
color of \(P\), by minimality. Also \(P\ne\varnothing\), since
otherwise \(A'\) is color-\(0\) homogeneous. For \(p\in P\) and
\(y\in X\) above \(\gamma_*\), suppose \(M_p(A',y)\notin J'\).
The thick \(p\)-fibers at \(y\) in those rows form a substock on
a \(J'\)-positive row set. It contains no \(p\)-edge, by triangle
exclusion. This contradicts minimality, so \(M_p(A',y)\in J'\).

The mark condition therefore holds on \(A'\) for \(L\cup P\) with
cutoff \(\gamma_*\). Since \(P\) is nonempty and disjoint from \(L\),
we have \(|L\cup P|\ge r+1\). This completes the induction.
At \(r=k\) we obtain data with \(L=K\), which was shown to be
impossible.
\end{proof}

\section{Cohen forcing and reflection}\label{sec:forcing}

For an index set \(I\), let \(\mathbb P_I\) consist of finite partial
functions \(I\times\omega\to\omega\), ordered by extension, with a
larger function a stronger condition. By the finite \(\Delta\)-system
lemma, every uncountable family of conditions contains an uncountable
subfamily whose domains form a \(\Delta\)-system and whose conditions
agree on its root. If one domain occurs uncountably often, restrict
to that domain and then to a common assignment. Otherwise choose
uncountably many distinct domains, form a \(\Delta\)-system, and
restrict to a common assignment on its finite root. In either case,
the subfamily is pairwise compatible. In particular,
\(\mathbb P_I\) is ccc and preserves \(\omega_1\) and \(\omega_2\).

\begin{lemma}[Reflection]\label{lem:reflection}
If \(\mathbb P_I\) adds a color-\(0\) \stock{} for a ground-model
coloring of \([\Omega]^2\), then that coloring already has a
color-\(0\) \stock{} in the ground model.
\end{lemma}

\begin{proof}
Work in the ground model. Let \(p\) force that \(\dot H\) is a
color-\(0\) \stock. Set \(r_{-1}=p\). For each \(n<\omega\), choose
\(q_n\) extending \(r_{n-1}\) that decides the \(n\)-th row of
\(\dot H\), say as \(a_n\). There are uncountably many distinct
ground vertices \(x\) in row \(a_n\) for which some \(p_{n,x}\)
extending \(q_n\) forces \(x\in\dot H\). If there were only
countably many possible members, \(q_n\) would force the slice
into that countable ground set, contrary to thickness.

Apply the \(\Delta\)-system argument to the domains of these
witness conditions, retaining an uncountable family with a common
root assignment \(r_n\). Each domain contains \(\operatorname{dom}(q_n)\),
so \(r_n\) extends \(q_n\). The petals in this family are pairwise
disjoint. The recursion yields increasing roots \(r_n\), and the
decided rows \(a_n\) are strictly increasing because each \(q_n\)
extends the earlier deciding conditions.

Let \(D=\bigcup_{n<\omega}\operatorname{dom}(r_n)\), a countable
set. In each row family discard the at most countably many
witnesses whose petals meet \(D\). In a recursion of length
\(\omega_1\), select uncountably many of the remaining witnesses
in each row while keeping the petals pairwise disjoint across
all the selections. At each step only countably many coordinates
have been used, each of which excludes at most one witness in the
current row family. Also exclude the countably many witnesses
already selected.

The resulting conditions are pairwise compatible. Their roots
agree on overlaps, and all petals are disjoint from \(D\) and
from each other. A common extension of any two witnesses forces
both of their vertices into \(\dot H\). The ground color of their
pair must therefore be \(0\). The selected vertices give a
ground-model color-\(0\) \stock.
\end{proof}

This argument uses compatible witness conditions, as in Golshani's
preservation analysis for a full-square target~\cite[Section~2]{Golshani}.
Here the increasing root sequence handles the countably many
thick rows required for the order type \(B\).

\begin{lemma}\label{lem:baire}
For \(I=\omega_2\), the forcing \(\mathbb P_I\) forces the category
hypothesis of Section~\ref{sec:category}.
\end{lemma}

\begin{proof}
In the extension, let a family of at most \(\aleph_1\) dense open
sets be given. Index it by a sequence of length at most
\(\omega_1\). Code each open set \(U\) by the set of finite strings
\(s\in\omega^{<\omega}\) whose basic cylinder is contained in \(U\).
The indexed codes have at most \(\aleph_1\) membership bits in total.
Working with a name for the sequence of codes, take a maximal
antichain deciding each membership bit. These antichains
are countable by the ccc, and the conditions on them use only
finitely many coordinates each. Thus there is \(S\subseteq I\) of
size at most \(\aleph_1\) in the ground model such that all the
codes belong to the intermediate extension by \(\mathbb P_S\).
If an initial condition is used to force the specified indexing,
include its coordinates in \(S\).

Choose \(i\in I\setminus S\). The product factorization of
\(\mathbb P_I\) makes the function at coordinate \(i\) Cohen-generic
over the intermediate extension. The density test for a code
is that every finite string has an extension in the code. This
test is absolute between the intermediate and full extensions.
The Cohen function at \(i\) extends a string in each code. Thus
in the full extension it belongs to every open set in the family.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose a ground-model coloring is a counterexample. Force with
\(\mathbb P_{\omega_2}\). The ordinal square is unchanged, and a
positive monochromatic triangle would already be present in the
ground model, since it consists of three ground vertices with fixed
edge colors. In the extension, Lemma~\ref{lem:baire} and
Proposition~\ref{prop:category} give a color-\(0\) homogeneous set
of order type \(B\), hence a color-\(0\) \stock. By
Lemma~\ref{lem:reflection}, such a stock exists in the ground model.
This is the desired contradiction.
\end{proof}

\end{document}